\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,fancyhdr}
\usepackage[hidelinks,pdftitle={Restart under one moment constraint: Dependent cutoffs and adaptation to an unknown harmonic mean},pdfsubject={Probability and randomized algorithms}]{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\N}{\mathbb N}

\newcommand{\ind}{\mathbf 1}
\newcommand{\op}{\operatorname{OPT}}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Pq}{\mathcal P_q}
\newcommand{\Exp}{\operatorname{Exp}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newtheorem{cor}{Corollary}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\begin{document}
\begin{center}
{\LARGE\bfseries Restart under one moment constraint\par}
\medskip
{\large Dependent cutoffs and adaptation to an unknown harmonic mean\par}
\end{center}

\begin{abstract}
A task is run repeatedly with independent runtimes until one attempt finishes within its cutoff. For a prescribed increasing concave moment we determine the minimax expected work and the unique optimal i.i.d.\ cutoff law. We allow dependence in a finite prefix, retaining these marginals and $k$-wise independence. For bounded strictly concave generators, exactly $k+2$ initial cutoffs are needed to improve simultaneously on every law except two unavoidable equalizers. For unbounded strictly concave generators the threshold is $k+1$, with one exception. We also give an integral criterion for a deterministic schedule to be controlled by a generalized mean.

At harmonic mean $h$ the calibrated minimax value $m(h)$ is of order $h\log h$. In both real and integer time we construct a schedule independent of $h$ with worst-case cost $m(h)+O(h/(\log h)^2)$. The proof gives a uniform expansion whose first distribution-dependent term is a negative squared distance between logarithmic transforms. At that scale near equality is equivalent to an exponential limit for the rescaled runtime together with uniform integrability of a logarithmic statistic.
\end{abstract}

\section{How much information does a restart require?}
Consider two tasks. One finishes after exactly $h$ steps. The other finishes in one step with probability $1/h$ and runs forever otherwise. They have the same harmonic mean. Repeating one-step attempts solves the second task in mean time $h$ and never solves the first when $h>1$. Yet there is a single random cutoff law giving exactly the same expected completion time on both tasks and on every other task with that harmonic mean.

Here we ask how far this equality can be pushed. If the mean is supplied, does independence of successive cutoffs sacrifice performance? If the mean is withheld, how much of the calibrated guarantee can a single schedule retain? We study both questions for fresh runs, with no setup charge and no observations apart from completion or timeout. The work spent on an interrupted run is lost.

The integer-time calibrated value is particularly simple. It is the unique $m>1$ solving
\[
                         \frac{\log m}{m-1}=\frac1h .
\]
For $h=100$ this gives about $648.46$ steps. The most difficult law at this mean is geometric. The two tasks above illustrate the conflict between easy inputs, and neither attains this value when its law is given to the scheduler.
\clearpage
\subsection*{Results and prior work}
For a known law the classical benchmark is the best expected cost obtained by repeating one cutoff \cite{LSZ,Lorenz}. Zamir \cite{Zamir} gave a guarantee in terms of the geometric mean. Scaman \cite[Lemmas 3--4, Theorems 5--6 and Section 6]{Scaman} studied reverse Jensen inequalities for restart algorithms. In particular, his bounds put the optimum between $h$ and $\e^2 h(1+\log h)$, and he identified the obstruction at the harmonic mean. Related bounds for restart on other time scales appear in \cite{SB}.

\paragraph{Known moment.}
\tref{moment} gives the exact upper envelope for every increasing concave generator in our class. It identifies a pair of equalizers. The runtime equalizes policies, and the i.i.d.\ policy equalizes runtime laws. The latter property leaves room for pointwise improvements. \tref{dependence} identifies precisely which laws admit simultaneous improvement by changing the joint distribution of a finite prefix while preserving all marginals and $k$-wise independence.

Schubr \cite[Sections 8--9]{Schubr} recently studied a different game in integer time. There one knows an upper bound on the optimum and minimizes the worst ratio to that optimum. He obtains an optimal i.i.d.\ law and improves the guarantee using alternating laws or exchangeable pairs. Under our moment constraint no policy can lower the minimax value. We study strict improvement away from the equalizing law while retaining the calibrated marginals.

\paragraph{Which means give constant factors?}
\tref{criterion} gives an integral test in the $C^1$ concave class. It is necessary even with knowledge of the law, and sufficient for one deterministic schedule independent of the generator. This addresses the characterization question for Scaman's parallel strategy in this class. The analytic growth implication also occurs in the theory of O-regular variation \cite[Theorem 2.11]{JSS}.

\paragraph{Unknown harmonic mean.}
Theorems~\ref{moment} and~\ref{risk} give, on each time scale, an explicit policy $\pi_1$ independent of $h$ for which
\begin{equation}\label{intro}
 0\le \sup_{P:\,\E_P(1/T)=1/h} C_{\pi_1}(P)-m(h)
       =O\bigl(h/(\log h)^2\bigr).
\end{equation}
The construction uses an auxiliary Poisson process to sample an ordered list of deadlines. A first choice of intensity leaves a positive worst-case excess of order $h/\log h$. A correction cancels that excess through a projection identity. The remaining squared distance gives an exact criterion for near equality at the scale $h/\log h$ in Corollary~\ref{rigid}. We do not know the smallest possible order of the excess in \eqref{intro}.

All logarithms without a base are natural. The proofs use the time spent up to success, including the actual duration of the final attempt.
\clearpage
\section{The calibrated game}\label{game}
Each runtime has law $P$ on $[1,\infty]$ or $\N\cup\{\infty\}$, with $\N=\{1,2,\ldots\}$. A policy $\pi$ pre-samples a sequence of cutoffs on the same time scale, independently of the runtimes. This represents all policies using private randomness and previous timeouts by sampling along the path of failures. At attempt $i$, a fresh $T_i$ succeeds if it is finite and $T_i\le R_i$. The attempt costs $\min(T_i,R_i)$. Noncompletion costs infinity. Write $C_\pi(P)$ for the mean total work.

Let $F_P(r)=\Prob_P(T\le r,T<\infty)$, $S_P=1-F_P$ and $A_P(r)=\E_P\min(T,r)$. Drop the subscript when unambiguous. The benchmark is
\begin{equation}\label{bench}
 \op(P)=\inf_{\pi} C_\pi(P)=\inf_{r:F(r)>0}\frac{A(r)}{F(r)} .
\end{equation}
Indeed, repeating a cutoff gives its ratio. Conversely, for every finite lower bound $a$ on these ratios we have $A(r)\ge aF(r)$ on each reached trial. Sum over trials. Finite cost forces eventual success. This also covers an empty infimum.

For $m>1$ put $\rho=1-1/m$. Define the runtime $Z_m$ by
\begin{equation}\label{Z}
 \Prob(Z_m>t)=
 \begin{cases}
 \rho\exp(-(t-1)/m),&t\ge1\quad\text{in real time},\\
 \rho^t,&t\in\N\quad\text{in integer time}.
 \end{cases}
\end{equation}
Take $Z_1=1$ and use the same notation for a variable and its law. Direct integration or summation gives $A_{Z_m}(r)=mF_{Z_m}(r)$ for every cutoff. Success on each reached attempt has probability at least $1/m$. Thus every policy costs exactly $m$ under $Z_m$.

\begin{theorem}[One moment]\label{moment}
Let $\ph$ be strictly increasing and concave, $C^1$ up to 1 in real time, with nonincreasing forward differences in integer time. Extend it by its limit at infinity. For $\ph(1)<q<\ph(\infty)$ put $\Pq=\{P:\E_P\ph(T)=q\}$. There is a unique $m>1$ such that $\E\ph(Z_m)=q$. Then
\[
 \sup_{P\in\Pq}\op(P)=\inf_\pi\sup_{P\in\Pq}C_\pi(P)=m .
\]
The unique optimal i.i.d.\ cutoff law $H$ has cost $m$ on the whole class. Under strict concavity $Z_m$ uniquely maximizes $\op$. The minimax value remains $m$ for the constraint $\E\ph(T)\le q$.
\end{theorem}

Here strict concavity on the integers means strictly decreasing forward differences. Existence of $m$ follows from strict stochastic increase, continuity and the endpoint limits in \eqref{Z}. Exponential tails on compact parameter ranges dominate the at-most-linear growth of $\ph$.
\clearpage
\subsection*{Proof of Theorem~\ref{moment}}
Define a tail $W(t)=H([t,\infty])=w(t)/w(1)$ at finite $t$, where
\[
 w(t)=
 \begin{cases}
 \displaystyle\int_t^\infty \exp(-(s-t)/m)\ph'(s)\dd s,&\text{real},\\[5pt]
 \displaystyle\sum_{j\ge0}\rho^j\Delta\ph(t+j),&\text{integer}.
 \end{cases}
\]
Here $\Delta\ph(t)=\ph(t+1)-\ph(t)$. The function $w$ is positive, finite and nonincreasing. Its limiting ratio gives the mass at infinity. For a cutoff law $J$ set
\[
 D_J(t)=\E_J\min(t,R)-mJ([t,\infty])\quad(t<\infty),
 \qquad D_J(\infty)=\E_JR .
\]
In real time $w'=w/m-\ph'$. On integers $\Delta D_H(t)=m W(t)-(m-1)W(t+1)$. Hence $D_H-m\ph/w(1)$ is constant on finite times. Its expectation under $Z_m$ follows from \eqref{Z}, giving
\begin{equation}\label{equal}
                 D_H(t)=\frac{m}{w(1)}(\ph(t)-q).
\end{equation}
For bounded $\ph$ we have $W(t)\to0$ and \eqref{equal} extends to infinity by monotone convergence. Otherwise $T$ is finite almost surely in the moment class. On averaging we see that the expected attempt cost equals $m$ times the success probability, or is at most this amount for a one-sided constraint. The cost is at least one, so the probability is positive. Renewal and \eqref{Z} give the value.

If an i.i.d.\ law $J$ is minimax, $\E_PD_J\le0$ for each $P\in\Pq$ with finite mean. Equality holds at $Z_m$. Perturb its density by $1\pm\eps f$ for bounded $f$ orthogonal to $1,\ph$ under $Z_m$. Both signs are feasible for small $\eps$. Thus $D_J$ annihilates all such tests. The functional $f\mapsto\E_{Z_m}fD_J$ factors through $(\E_{Z_m}f,\E_{Z_m}f\ph)$, so $D_J$ is affine in $\ph$ almost surely. Left continuity, full support and the atom at 1 extend the identity to all finite $t$. The value $D_J(1)=1-m$ and zero average fix it as \eqref{equal}. The tail difference $V$ solves $m V(t)=\int_1^t V(s)\dd s$ or $V(t)=\rho V(t+1)$. Either forces $V=0$.

Write $B_P=A_P-mF_P$. Under strict concavity $H$ charges every open interval or every integer. If $\op(P)=m$ then $B_P\ge0$ and $\int B_P\dd H=0$ by \eqref{equal}. Right continuity forces equality at every finite cutoff. Consequently $F(1)=1/m$ and $mF'=1-F$ or $m\Delta F=1-F$. These equations give \eqref{Z}.\hfill$\square$
\clearpage
\section{How many cutoffs must be coupled?}\label{dep}
We work on the equality class $\Pq$ and assume strict concavity throughout this section. The marginals in this question refer to the pre-sampled sequence along failures. Conditioning on having reached a particular attempt can change its marginal.

\begin{lemma}[Occupation under the equalizer]\label{occ}
If $\pi$ is minimax, the expected counting measure of cutoffs actually attempted under $Z_m$, divided by its total mass, is $H$.
\end{lemma}
\begin{proof}
Write $\nu_P$ for the expected counting measure. The contribution at position $i$ is its cutoff law weighted inside the expectation by $\prod_{j<i}S_P(R_j)$. Let $Q\in\Pq$ have finite mean and put $P_u=(1-u)Z_m+uQ$. For $0<u<1/2$ the weights are at most $(1-1/(2m))^{i-1}$. Since $B_{P_u}=u B_Q$ and success occurs almost surely,
\[
            0\ge C_\pi(P_u)-m=u\int B_Q\dd\nu_{P_u}.
\]
The function $B_Q$ is bounded. Divide by $u$ and let $u\downarrow0$ by dominated convergence. The normalized measure $J=\nu_{Z_m}/\nu_{Z_m}([1,\infty])$ satisfies $\E_QD_J\le0$ for all these $Q$. The bounded perturbations used in the proof of \tref{moment} have finite mean, so the same argument gives $J=H$.
\end{proof}

A prefix of length $n$ may have an arbitrary joint distribution. The subsequent cutoffs are independent draws from $H$, independent of that prefix. We impose $k$-wise independence with law $H$, meaning every subcollection of at most $k$ coordinates has product law. Write $S_*=S_{Z_m}$ and put
\[
 \mathcal A=\{P\in\Pq:S_P=b+aS_* \text{ on all finite cutoffs, for some }a,b\}.
\]

\begin{theorem}[Sharp prefix lengths]\label{dependence}
For every integer $k\ge1$ the following hold.
\begin{enumerate}
\item With a prefix of length $k+1$, every minimax policy under this restriction costs $m$ on $\mathcal A$. A single such policy costs strictly less on all of $\Pq\setminus\mathcal A$.
\item For bounded $\ph$, a prefix of length $k+2$ suffices for simultaneous strict improvement except at $Z_m$ and the unique law $P_0\in\Pq$ on $\{1,\infty\}$. Neither exception can be improved even with unrestricted dependence and marginals $H$. The length $k+2$ is minimal.
\item For unbounded $\ph$, $\mathcal A=\{Z_m\}$, and the minimum prefix length for strict improvement at all other laws is $k+1$.
\end{enumerate}
\end{theorem}
\clearpage
\subsection*{The obstruction for a short prefix}
Let $K$ be the signed difference between the law of the first $k+1$ cutoffs and $H^{\otimes(k+1)}$. Every proper marginal of $K$ vanishes. Under $Z_m$, the expected counting measures from the first $k$ and from all positions after $k+1$ are multiples of $H$. Thus by \lref{occ} the contribution at $k+1$ is also a multiple of $H$. Its mass is fixed by independence of the first $k$ coordinates. Subtracting the product case gives the signed measure identity
\[
           \int \prod_{j=1}^k S_*(r_j)\,K(\dd r_1,\ldots,\dd r_k,\dd y)=0
\]
in the final coordinate $y$. For $P\in\mathcal A$ replace each $S_*$ by $S_P$ and expand. Every lower order term vanishes by a proper marginal condition. The identity at infinity, if needed, follows by taking limits. The cost difference is the integral of this zero measure against $B_P(y)$, since the continuation after the prefix has expected cost $m$. Absolute integrability follows from $\int |B_P|\dd H<\infty$.

For bounded $\ph$, $H$ is supported on finite cutoffs. The survival of $P_0$ is constant there, so every attempted position contributes its ordinary $H$-average times the same reach probability as in the i.i.d.\ policy. Also $\mathcal A$ contains every mixture of $P_0$ and $Z_m$, giving the short-prefix obstruction at their nontrivial mixtures. For unbounded $\ph$, finiteness of the moment forces $b=0$, and the moment then forces $a=1$.
 
\subsection*{A linear identity for the gain}
For a bounded test $f$ supported on bounded finite cutoffs with $\int f\dd H=0$, let $L_f(\infty)=0$ and set
\[
 L_f(t)=mf(t)+
 \begin{cases}
 \displaystyle\frac{\int_{[t,\infty)} f(r)H(\dd r)}{-W'(t)},&\text{real},\\[6pt]
 \displaystyle\frac{\sum_{r>t} f(r) H(\{r\})}{H(\{t\})},&\text{integer}.
 \end{cases}
\]
The continuous density $-W'$ is strictly positive on finite intervals, since $w(t)/m$ averages future values of the strictly decreasing $\ph'$. In integer time every denominator is positive. Thus $L_f$ is bounded. By integrating in the other order,
\begin{equation}\label{square}
 \int S_P L_f\dd H=\int B_P f\dd H,\qquad
 \int L_f\dd H=\int (r-1)f(r)H(\dd r).
\end{equation}
Indeed $B_P(r)=1-m+mS_P(r)+\int_1^r S_P(t)\dd t$ on finite times, with a sum over $1\le t<r$ in integer time.
\clearpage
\subsection*{Attaining both lengths}
Set $g(r)=1/r-\E_H(1/R)$, using $1/\infty=0$. For $n=k+1$ or $k+2$, take the prefix density relative to $H^{\otimes n}$ to be
\begin{equation}\label{density}
 1-\eps L_f(r_1)\left(\prod_{j=2}^{n-1}g(r_j)\right)f(r_n).
\end{equation}
For $n=k+1$ additionally require $\int rf(r)H(\dd r)=0$, so $L_f$ is centered. Choose $\eps>0$ small enough for nonnegativity. The product has at least $k+1$ centered factors. Integrating out all but $k$ variables leaves product marginals, the familiar centered-product construction for limited independence \cite[Theorem 5.8]{copula}. The first $n-1$ cutoffs are independent because $f$ is centered.

Only the last conditional contribution can change. Using \eqref{square}, its change in total expected cost is
\begin{equation}\label{gain}
            -\eps\left(\int B_P f\dd H\right)^2
                       \left(\int S_P g\dd H\right)^{n-2}.
\end{equation}
An empty product is one. The last integral is a covariance of two nonincreasing functions. By taking independent copies it is strictly positive unless $S_P$ is constant $H$-almost everywhere. Right continuity and full support then imply constant survival on all finite cutoffs, possible only at $P_0$ when $\ph$ is bounded.

For $n=k+2$ take all differences of normalized indicators of bounded intervals with rational endpoints and positive $H$ mass, or of individual integer points. Mix the resulting policies with positive weights summing to one. Vanishing of every squared term forces $B_P$ constant on finite times by right continuity. At a possible atom of $H$ at infinity, \eqref{equal} implies $\E_PT<\infty$, so the identity extends there. The constant is zero by \eqref{equal}, forcing $P=Z_m$.

For $n=k+1$ take ordered disjoint triples of such intervals, writing $u_i$ for the normalized indicators and $t_i=\int r u_i(r)H(\dd r)$. Use
\[
 f=(t_2-t_3)u_1+(t_3-t_1)u_2+(t_1-t_2)u_3 .
\]
The two centering conditions hold. If every squared term vanishes, the three average points $(t_i,\int B_Pu_i\dd H)$ are always collinear. Shrinking intervals to distinct finite points from the right shows $B_P$ is affine. For slope $b$, the integral formula after \eqref{square} gives $mS_P'=b-S_P$ or $m\Delta S_P=b-S_P$. In real time the formula first gives absolute continuity. Among survival functions the solutions are exactly the affine functions of $S_*$. Mixing as above proves the short-prefix assertion. A prefix of length at most $k$ has product law, proving minimality in the unbounded case.\hfill$\square$

If the marginal restriction is dropped, use \eqref{density} with $n=2$ and only $\int f\dd H=0$. The first cutoff has law $H$ and the second marginal may change. Equation \eqref{gain} then improves simultaneously at every $P\ne Z_m$ by the two-interval tests.
\clearpage
\section{Which means admit a uniform constant?}
Let $\ph$ be $C^1$, strictly increasing and concave on the real half-line with $f=\ph'>0$. Define the generalized mean $\mu_\ph=\ph^{-1}(\E\ph(T))$, with the upper endpoint interpreted as infinity. Put $M_\beta=(\E T^{-\beta})^{-1/\beta}$ for $0<\beta<1$. Constants in this section are independent of the runtime law.

\begin{theorem}[Integral criterion]\label{criterion}
In real time the following conditions are equivalent.
\begin{enumerate}
\item For some $C$, $\op(P)\le C\mu_\ph$ for every law $P$.
\item The quantity $K_\ph=\sup_{x\ge1}\big(\int_1^x tf(t)\dd t\big)/(x^2 f(x))$ is finite.
\item For some $0<\beta<1$ and some $C$, $M_\beta\le C\mu_\ph$ for every law.
\item The deterministic sequence below costs at most $C\mu_\ph$ for every law, for some $C$.
\end{enumerate}
The best constant in the first condition is $\sup_{m\ge1}m/\mu_\ph(Z_m)$.
\end{theorem}

\begin{proof}[Proof of necessity and the power comparison]
The last assertion follows from \tref{moment}. Assume the first condition with $C\ge1$, and take $m=Cx$. Since $\E\ph(Z_m)\ge\ph(x)$,
\[
 \int_1^x \Prob(Z_m\le t) f(t)\dd t
 \le\int_x^\infty \Prob(Z_m>t)f(t)\dd t\le m f(x).
\]
For $1\le t\le x$ the survival is at most $\e^{-t/m}$, so the distribution function is at least $t/(2m)$. Consequently $K_\ph\le2C^2$.

Suppose now $K_\ph<\infty$. Put $G(x)=f(1)+\int_1^x tf(t)\dd t$. Then $a x^2 f(x)\le G(x)\le b x^2 f(x)$ for some $a>0$, $b\ge2$. For $x\ge2$, integrate over $[x/2,x]$ for the lower bound and absorb $f(1)$ into a multiple of the integral for the upper bound. Compactness handles the rest. Since $G'/G\ge1/(bx)$, with $\beta=1-1/b$ and $D=b/a$ we obtain
\begin{equation}\label{growth}
       f(t)/f(x)\le D(x/t)^{1+\beta}\qquad(1\le t\le x).
\end{equation}
Indeed $G(t)\le G(x)(t/x)^{1/b}$. For $f\to0$ this growth implication is also the case $\sigma=1/f$, $\alpha=2$ of \cite[Theorem 2.11]{JSS}.

Take $x=\mu_\ph<\infty$. If $\Prob(T\le2x)\ge1/2$, then $\E(x/T)^\beta\ge2^{-1-\beta}$. Otherwise the expected positive part of $\ph(T)-\ph(x)$ is at least $xf(2x)/2\ge xf(x)2^{-2-\beta}/D$. The negative part has equal expectation and, by integrating \eqref{growth}, is at most $(D/\beta)xf(x)(x/T)^\beta$ pointwise. This again gives the third condition.
\end{proof}
\clearpage
\subsection*{A single sequence for all admissible generators}
For $k=0,1,\ldots$, run the following block, in increasing order of $j$,
\[
  \text{cutoff }2^{k-j}\quad\text{repeated}\quad
  N_j=\left\lceil\frac{2^j}{(j+1)^2}\right\rceil
  \quad\text{times},\qquad 0\le j\le k .
\]
The full block costs at most $C_0 2^k$ because $\sum_j N_j2^{-j}<\infty$. For fixed $0<\beta<1$ we have $N_j\ge c_\beta 2^{\beta j}$. For every $1\le t\le 2^k$ use the cutoff at $j=\lfloor\log_2(2^k/t)\rfloor$, which is at least $t$. With $M=M_\beta<\infty$ this gives
\begin{align*}
 \sum_{j=0}^k N_j F(2^{k-j})
 &\ge c_\beta 2^{-\beta}2^{k\beta}\E[T^{-\beta}\ind_{\{T\le 2^k\}}]\\
 &\ge c_\beta 2^{-\beta}\big((2^k/M)^\beta-1\big).
\end{align*}
The chance of failing the block is at most the exponential of minus this sum. Work through $k_0=\lceil\log_2 M\rceil$ is $O(M)$. Reaching block $k_0+l$ for $l\ge1$ requires failure of the previous block. Thus the remaining expected work divided by $M$ is at most
\[
    2C_0\sum_{l\ge1} 2^l\exp\{-c_\beta 2^{-\beta}
                          (2^{(l-1)\beta}-1)\}<\infty .
\]
This proves the fourth condition, which implies the first by definition and completes \tref{criterion}. Scaman's parallel strategy also achieves $O_\beta(M_\beta)$ by applying \cite[Theorem 5]{Scaman} to $1-t^{-\beta}$. Hence the same criterion characterizes that strategy's constant-factor class under our hypotheses.

\paragraph{Integer time.}
For generators defined on the real half-line as above, all four conditions are still equivalent on integer inputs. Sufficiency already uses integer cutoffs. For necessity, let $Y=\lfloor Z_m\rfloor$ for the real law. At every integer $k\ge1$,
\[
 \E\min(Y,k)\ge\tfrac12\E\min(Z_m,k+1)\ge\tfrac m2\Prob(Y\le k).
\]
The first inequality holds pointwise inside the expectation. Thus $\op(Y)\ge m/2$ while $\mu_\ph(Y)\le\mu_\ph(Z_m)$. Use the necessity argument with $2C$.

\paragraph{At the threshold.}
For $\ph(t)=1-t^{-\alpha}$, $\alpha>0$, the test passes exactly for $\alpha<1$. If $tf'(t)/f(t)\to-2$, for each fixed $R>1$ the ratio $t^2 f(t)/(x^2 f(x))$ tends to one uniformly on $[x/R,x]$ by integrating its logarithmic derivative. This interval contributes $(1+o(1))\log R$ to the test, proving divergence. In contrast, $f(t)=t^{-3/2}\exp(\sin(\log t))$ has curvature oscillating between $-5/2$ and $-1/2$ but satisfies $K_\ph\le 2\e^2$.
\clearpage
\section{An unknown harmonic mean}\label{harm}
Take $\ph(t)=1-1/t$, $p=\E(1/T)=1/h$ and $1<h<\infty$. Then
\[
                         h\le\op(P)\le m(h) .
\]
The lower bound \cite[Lemma 4]{Scaman} follows from $F(r)\le\E[\min(T,r)/T]\le p A(r)$ for finite $r$, using opposite monotonicity, and then taking limits. It is attained by the law on $\{1,\infty\}$. The upper value follows from \tref{moment} and is attained only at $Z_m$, where $m=m(h)$ satisfies
\begin{equation}\label{hm}
 p=\begin{cases}
 [1+(1-1/m)\e^{1/m} E_1(1/m)]/m,&\text{real},\\
 (\log m)/(m-1),&\text{integer}.
 \end{cases}
\end{equation}
Here $E_1(a)=\int_a^\infty \e^{-v}\dd v/v$. Integrate $1/t$ against \eqref{Z}, or sum the geometric series using $\sum_{k\ge1}\rho^k/k=-\log(1-\rho)$. Set
\[
  L=\log m,\qquad c=\begin{cases}1&\text{real},\\ \gamma&\text{integer},\end{cases}
  \qquad \gamma=\text{Euler's constant}.
\]
Since $E_1(a)=-\gamma-\log a+O(a)$ as $a\downarrow0$, we have $mp=L+c-\gamma+O(L/m)$ and $m\sim h\log h$. The expansion of $E_1$ follows by integration by parts in $\int_0^\infty \e^{-v}\log v\dd v=-\gamma$, and bounding the derivative of $E_1(a)+\log a$ near zero.

\subsection*{A distribution-sensitive comparison}
Let $Y$ have the unit exponential distribution. On $y>0$ write
\[
 M_P(y)=\E_P\log(1+my/T),\qquad
 A_*(y)=\E\log(1+y/Y),\qquad
 \norm{f}^2=\int_0^\infty \e^{-y}|f(y)|^2\dd y.
\]
The reciprocal of an infinite runtime is zero. Jensen gives $M_P(y)\le\log(1+mpy)$, and $M_P$ is 1-Lipschitz in $\log y$.
\begin{theorem}[Adaptation and the shape of the risk]\label{risk}
The policies $\pi_0,\pi_1$ of \sref{clock} use neither $h$ nor $P$. With $N=1+M_P(1)$, uniformly as $h\to\infty$,
\begin{align}
 \frac{C_{\pi_0}(P)-m}{m}
   &=\frac{\norm{A_*}^2-\norm{M_P}^2}{2L^2}
           +O(N^3/L^3),\label{plain}\\
 \frac{C_{\pi_1}(P)-m}{m}
   &=-\frac{\norm{M_P-A_*}^2}{2L^2}
           +O(N^3/L^3).\label{correct}
\end{align}
In particular \eqref{intro} holds. The worst excess of $\pi_0$ is asymptotic to $(\pi^2/6-1)h/\log h$.
\end{theorem}
\clearpage
\section{Sampling the cutoffs on an auxiliary clock}\label{clock}
The clock $x$ below labels random choices. In our cost model generating the cutoffs is free. Poisson restart in elapsed time has been studied with constant and time-dependent rates \cite{Reuveni,KT}. Here the points on the auxiliary clock carry \emph{marks} that specify successive trial lengths. Only these marks are used on the processor.

Put $\ell(x)=c+\log(1+x)$, $g(x)=1/\ell(x)$, $w(x)=4+\ell(x)$, and $I(x)=\int_0^x g(s)\dd s$. For $x>0,t\ge1$ set
\begin{equation}\label{kernel}
 \Phi(x,t)=\int_0^x\frac{g(s)}{t+x-s}\dd s,\qquad
 Q(x,t)=\int_0^x\frac{g(s)}{(t+x-s)^2}\dd s .
\end{equation}
The uncorrected rule uses $Q$. For the correction we need only the following scalar functions, with $u>0$ and $z=(1+u)^{-1}$,
\begin{align}
 f(u)&=\log(1+1/u),\qquad
 b(u)=\int_0^1\frac{f(u)-r f(u/r)}{1-r}\dd r,\label{bdef}\\
 D(u)&=-\frac{u b'(u)}{1+u},\qquad
 H(u)=\int_u^\infty D(v)\frac{\dd v}{v},\qquad
 \eta(x,t)=\frac{H(t/x)}{w(x)^2} .\label{etadef}
\end{align}
In this section $H$ denotes the correction function. The calibrated cutoff measure is no longer used. For $j=0,1$ put
\begin{equation}\label{qrule}
 Q_j(x,t)=Q(x,t)-j\,\partial_x\eta(x,t),\quad
 \partial_x\eta(x,t)=\frac{D(t/x)-\alpha(x) H(t/x)}{xw(x)^2},
 \quad\alpha(x)=\frac{2x}{(1+x)w(x)} .
\end{equation}

\paragraph{Policy $\pi_j$.}
Generate points $x>0$ of a Poisson process with intensity $Q_j(x,1)\dd x$. At each point independently draw a real cutoff with tail $Q_j(x,t)/Q_j(x,1)$ given the point. Use the marks in order, flooring them in integer time. Equivalently, starting from $x_0=0$, repeat the following steps.
\begin{enumerate}
\item Draw an independent unit exponential $E_i$. Solve $V_j(x_i,1)=V_j(x_{i-1},1)+E_i$, where
\begin{equation}\label{V}
 V_j(x,t)=I(x)/t-\Phi(x,t)-j\eta(x,t).
\end{equation}
\item Draw an independent uniform $U_i$ in $(0,1)$. Solve $Q_j(x_i,t)=U_iQ_j(x_i,1)$ for $t$, and apply this cutoff or its floor to the next fresh run.
\end{enumerate}
We extend $V_j(0,t)=0$ by continuity. Since $\partial_x\Phi=g(x)/t-Q$, the cumulative intensity at threshold $t$ is exactly $V_j(x,t)$. We check validity and then explain the choice of $b$.
\clearpage
\subsection*{Validity at every time, including the first trial}
For $u>0$, differentiation under the integral in \eqref{bdef} gives
\[
 a(u)=-u b'(u)
   =\int_0^1\frac{1/(1+u)-r^2/(u+r)}{1-r}\dd r .
\]
The quotient is the average, over $r\le v\le1$, of $1-u^2/(u+v)^2$. This is positive almost everywhere, at most $2/(1+u)$, and nonincreasing in $u$. Its absolute logarithmic derivative with respect to $u$ is at most two, as is seen by differentiation. It follows that
\[
 0<D(u)\le\frac2{(1+u)^2},\qquad -3D(u)\le uD'(u)\le0,
 \qquad 0<H(u)\le\frac{2}{u(1+u)} .
\]
For the last inequality use $1/v\le1/u$ in \eqref{etadef}. We also have $H(u)\le C(1+|\log u|)$ for $u\le1$, and $\int_0^\infty H=\int_0^\infty D<\infty$ by Tonelli.

Since $g$ is decreasing, with $u=t/x$,
\[
 Q(x,t)\ge\frac{1}{\ell(x)x u(1+u)},\qquad
 -\partial_t Q(x,t)\ge\frac{1+2u}{\ell(x)x^2u^2(1+u)^2}.
\]
Using $\alpha\le2/w$ in \eqref{qrule} bounds the two perturbation ratios by
\[
 \frac{|\partial_x\eta|}{Q}\le \frac{\ell}{w^2}(2+4/w),\qquad
 \frac{|\partial_{tx}\eta|}{-\partial_t Q}
        \le\frac{\ell}{w^2}(6+4/w).
\]
Both are less than $1/2$ since $\ell/(4+\ell)^2\le1/16$ and $w>4$. Thus $Q_j$ is positive, strictly decreasing in $t$, and tends to zero. The intensity is locally integrable. Its integral at $t=1$ diverges by the lower bound for $Q$, so \eqref{V} samples an infinite sequence with no finite accumulation.

\paragraph{Closed forms for computation.}
Writing $\operatorname{Li}_2(z)=\sum_{n\ge1} z^n/n^2$, one has
\begin{align*}
 b(u)&=(1+u)f(u)-1+\operatorname{Li}_2(z),\\
 H(u)&=z(1+f(u))-\operatorname{Li}_2(z),\qquad
 D(u)=z-(1-z)^2 f(u).
\end{align*}
For the first identity, split the integrand as $f(u/r)+[f(u)-f(u/r)]/(1-r)$ and use $f(u)-f(u/r)=-\log(1-z(1-r))$. Differentiation gives the remaining identities using $H(\infty)=0$. In particular $0\le b(u)\le C(1+f(u))$.
\clearpage
\subsection*{Why this correction works}
There are two identities behind the choice of $H$. One is local in the cutoff. The other averages over clock times and takes the scalar product with the limiting exponential profile.

\begin{lemma}[Projection identity]\label{projection}
Put $d_*=\int_0^\infty D(v)\dd v$. For $u,v>0$,
\begin{align}
 H(u)-\int_0^u D(s)\dd s&=b(u)-d_* ,\label{local}\\
 \int_0^\infty \e^{-y} b(v/y)\dd y
   &=\int_0^\infty \e^{-y} A_*(y)\log(1+y/v)\dd y.\label{proj}
\end{align}
Consequently, writing $B_P^*(y)=\E_P b(T/(my))$ with $b(\infty)=0$,
\[
      \int_0^\infty\e^{-y} B_P^*(y)\dd y=\ip{A_*}{M_P}
\]
for the inner product associated to the norm of \sref{harm}.
\end{lemma}
\begin{proof}
The derivative on the left of \eqref{local} is $-(1+u)D(u)/u=b'(u)$. Pass to infinity to identify the constant. For the second identity, integrate the exponential representation of $1/(s+Y)$ over $0\le s\le y$ and take expectations. This gives
\[
       A_*(y)=\int_0^\infty\frac{1-\e^{-wy}}{w(1+w)}\dd w.
\]
Use this formula on the right of \eqref{proj}. For each fixed $w>0$ write $r=1/(1+w)$ and rescale the second integral below,
\begin{align*}
 &\int_0^\infty(\e^{-y}-\e^{-(1+w)y})f(v/y)\dd y\\
 &\hspace{20mm}=\int_0^\infty \e^{-y}\bigl[f(v/y)-r f(v/(ry))\bigr]\dd y .
\end{align*}
The bracket is nonnegative. Changing from $w$ to $r$ turns the measure $\dd w/[w(1+w)]$ into $\dd r/(1-r)$ with reversed limits. Tonelli and \eqref{bdef} give \eqref{proj}. Averaging proves the last assertion.
\end{proof}

In the cost functional the uncorrected schedule produces the quadratic term $-\norm{M_P}^2/2$. Identity \eqref{local} makes the change in its integrand proportional to $b$ plus a constant. After averaging, \eqref{proj} supplies exactly the linear term needed to center the square at $A_*$. The reference law $Z_m$ supplies the constant because every schedule has cost $m$ on it.
\clearpage
\section{From intensities to expected work}\label{cost}
Use the convention that functions $\Phi,\eta,Q_j,V_j$ vanish at $t=\infty$. For a fixed runtime $t$ put
\begin{equation}\label{instant}
 U_j(x,t)=\begin{cases}
 Q_j(x,1)+\int_1^t Q_j(x,r)\dd r,&\text{real},\\
 \sum_{k=1}^t Q_j(x,k),&\text{integer}.
 \end{cases}
\end{equation}
This is the arrival intensity times expected work at that point given $t$, by integrating the tail of the minimum. Success points up to $x$ have mean count $\E_P V_j(x,T)$. Independence of markings and the void probability give
\begin{equation}\label{exactC}
 C_{\pi_j}(P)=\int_0^\infty
  \exp\{-pI(x)+\E_P(\Phi(x,T)+j\eta(x,T))\}\,\E_P U_j(x,T)\dd x .
\end{equation}
Indeed, on a finite interval condition on the Poisson count. Each point has density proportional to the intensity. In summing the cost contributions select one point at $x$, requiring each of the other points to avoid success before $x$. Summing the Poisson series yields the arrival intensity times $\exp(-\E_P V_j(x,T))$. Monotone convergence extends the formula to all points, including infinite cost if completion fails.

\begin{lemma}[Cost at an auxiliary time]\label{costlemma}
Set $B(x)=U_0(x,\infty)$. It is bounded, with $B(x)=1+O(\ell(x)^{-2})$ at infinity. Uniformly for $x\ge2$, on either time scale, with $u=t/x$,
\begin{align}
 \Phi(x,t)&=f(u)/\ell(x)+O(\ell(x)^{-2}),\label{Phi}\\
 U_j(x,t)&=B(x)-\Phi(x,t)
    -\frac{j}{w(x)^2}\int_0^u D(v)\dd v+O(\ell(x)^{-3}+1/t).\label{U}
\end{align}
\end{lemma}
\begin{proof}
The baseline is $B(x)=\int_0^x g(s)K(x-s)\dd s$, with
\[
 K(v)=\begin{cases}
 (1+v)^{-2}+(1+v)^{-1},&\text{real},\\
 \sum_{k\ge1}(k+v)^{-2},&\text{integer}.
 \end{cases}
\]
Both kernels are $O((1+v)^{-1})$ and $\int_0^x K(v)\dd v=\ell(x)+O(1/x)$ at infinity. In integer time the integral is $\sum_{k\ge1}(1/k-1/(k+x))$. At integer $x$ this is the harmonic sum, and monotonicity supplies the estimate in between.
\clearpage
Replacing $g(s)$ by $g(x)$ in either convolution for $B$ or $\Phi$ costs $O(\ell(x)^{-2})$ uniformly in $t$. The part $s<\sqrt{x}$ costs $O(x^{-1/2})$ for large $x$. On the rest use
\[
 0\le g(s)-g(x)\le C\ell(x)^{-2}\log(x/s),\qquad
 \int_0^x\frac{\log(x/s)}{x-s}\dd s<\infty ,
\]
where scaling removes $x$ from the integral. This proves the estimate for $B$ and \eqref{Phi}. Boundedness on compact intervals follows from continuity. For real time $B-U_0=\Phi$ exactly. For integer $t$, by monotonicity of $Q$,
\[
 \Phi(x,t+1)\le\sum_{k>t} Q(x,k)\le\Phi(x,t),\qquad
 \Phi(x,t)-\Phi(x,t+1)\le Q(x,t)\le1/(ct).
\]
Finally in real time
\[
 U_0-U_1=\frac{1}{w^2}\int_{1/x}^u (D(v)-\alpha H(v))\dd v
                        +\partial_x\eta(x,1).
\]
The term with $\alpha$ is $O(w^{-3})$, extending the lower limit to zero costs $O(1/(xw^2))$ for the $D$ term, and the endpoint term is $O(1/(xw^2))$ since $\alpha H(1/x)=O(1)$. For integer time the sum divided by $x$ for each of $D,H$ differs from its integral from $1/x$ to $u$ by at most its value at $1/x$ divided by $x$, by monotonicity. This gives the same estimate. Limits include $t=\infty$.
\end{proof}

\subsection*{Cancellation at a fixed clock time}
To apply \eqref{exactC}, write
\[
 M=\E_P f(T/x),\qquad R=\E_P\Phi(x,T),\qquad
 J=\E_P\eta(x,T),\qquad
 D_0=\E_P\int_0^{T/x}D(v)\dd v.
\]
Uniformly for large $x$ with $M\le\ell(x)$, \lref{costlemma} and \eqref{local} give
\begin{align}
 &\exp(R+jJ)\,\E_P U_j(x,T) \notag\\
 &\quad=B(x)+\frac{-M^2/2+j(\E_P b(T/x)-d_*)}{\ell(x)^2}
        +O\left(\frac{(1+M)^3}{\ell(x)^3}+p\right). \label{cancel}
\end{align}
Indeed $R=M/\ell+O(\ell^{-2})$, $J=O((1+M)/\ell^2)$, and $D_0$ is bounded. Multiply $\exp(R+jJ)$ through degree two by $B-R-jD_0/w^2$. The first-order remainder $(B-1)R$ is of the stated error size. The quadratic term is $-R^2/2$, and $J-D_0/w^2=(\E_P b(T/x)-d_*)/w^2$. Replacing $w$ by $\ell$ there costs $O((1+M)/\ell^3)$. The Taylor remainder is uniform because the exponential argument stays bounded.
\clearpage
\section{A uniform expansion over runtime laws}\label{expansion}
We now integrate \eqref{cancel} and compare to the equalizer at the \emph{same} moment. This avoids having to determine an absolute expansion of the baseline cost.

\subsection*{Controlling the clock}
Globally, $U_j\le3B/2$, since $Q_j\le3Q/2$. Also $\Phi(x,t)\le B(x)$ in real time, and in integer time $\Phi(x,t)\le\Phi(x,1)\le B(x)$ by integral comparison. The correction is bounded since $t\ge1$. Thus the integrand of \eqref{exactC} is at most $C\exp(-pI(x))$.

Write $x=my$. Because $I(x)\ge x/\ell(x)$ and $mp=L+O(1)$, for all large $m$ and $y>0$,
\[
            p I(my)\ge c_1 y/(1+\log_+ y)
\]
for a numerical $c_1>0$. Therefore in $C_{\pi_j}/m$ the ranges $0<y<L^{-4}$ and $y>L$ contribute $O(L^{-4})$ in total. For the upper tail the displayed bound grows at least as a constant times $\sqrt y$. It also proves finite cost for each fixed $p>0$, with a constant depending on $p$.

In the remaining range $L^{-4}\le y\le L$ we have $\ell(my)=L+O(1+|\log y|)$ and
\[
 I(x)=x/\ell(x)+O(x/\ell(x)^2),\quad
 pI(my)=y\bigl(1+O((1+|\log y|)/L)\bigr).
\]
The first estimate follows by splitting at $\sqrt x$ as in \lref{costlemma}. Here $M=M_P(y)\le\log(1+mpy)=O(\log L)$, so \eqref{cancel} applies. Moreover $M_P(y)\le M_P(1)+|\log y|$. In the second-order term we may replace $\exp(-pI(my))/\ell(my)^2$ by $\e^{-y}/L^2$. Indeed the absolute weight error is at most
\[
          C L^{-3}(1+y)(1+|\log y|)\e^{-y/2}.
\]
Multiplying by $C(1+M_P(y))^2$ and integrating gives $O(N^3/L^3)$. The integrated error in \eqref{cancel} has the same bound since $p=O(L/m)$. Extending the second-order integral to the two omitted tails costs $O(N^3/L^3)$ by the logarithmic bound on $M_P$ and the bound on $b$.

Putting $B_m=\int_0^\infty \exp(-pI(my))B(my)\dd y$ and using \lref{projection}, the result is
\begin{equation}\label{int}
 \frac{C_{\pi_j}(P)}m
 =B_m+\frac{-\norm{M_P}^2/2+j(\ip{A_*}{M_P}-d_*)}{L^2}
           +O(N^3/L^3).
\end{equation}
Both the baseline and $d_*$ are common to the entire moment class.
\clearpage
\subsection*{Centering at the exponential law}
Let $Y\sim\Exp(1)$. Uniformly for $y>0$,
\begin{equation}\label{couple}
                  |M_{Z_m}(y)-A_*(y)|=O((1+L)/m).
\end{equation}
Indeed the test $v\mapsto\log(1+y/v)$ is 1-Lipschitz in $\log v$. In real time take $Z_m=1$ with probability $1/m$ independently of $Y$, and $1+mY$ otherwise. The atom contributes at most $(L+\E|\log Y|)/m$ to the mean absolute log difference between $Z_m/m$ and $Y$. The other term is bounded by
\[
          \E\log(1+1/(mY))=O((1+L)/m)
\]
by splitting the integral at $1/m$ and 1. In integer time use $Z_m=\lceil Y/(-\log\rho)\rceil$, so the scale change costs $O(1/m)$ and rounding has the same integral bound.

Apply \eqref{int} to $Z_m$, whose work is $m$ exactly, and subtract. By \eqref{couple} we may use $A_*$ in place of $M_{Z_m}$. This proves \eqref{plain} and \eqref{correct} by completing the square.

\subsection*{The two worst-case guarantees}
Jensen's inequality gives $N=O(\log L)$ uniformly. For the corrected policy, $\norm{M_P-A_*}^2\ge c_2 N^2$ once $N$ exceeds a sufficiently large fixed constant. Indeed integrate over $[1,2]$, on which $M_P\ge N-1$ and $A_*$ is bounded. Thus the negative term absorbs the error in \eqref{correct} for large $N$. For bounded $N$ the excess is at most $O(m/L^3)=O(h/(\log h)^2)$. The lower bound in \eqref{intro} is forced by $Z_m$.

For the uncorrected policy the error in \eqref{plain} is $o(L^{-2})$ uniformly. The two-point law with mass $p$ at 1 and the rest at infinity has $\norm{M_P}\to0$, by $M_P(y)=p\log(1+my)$. Hence the leading worst excess is $m\norm{A_*}^2/(2L^2)$.

To compute the constant, integration by parts gives $A_*(y)=\gamma+\log y+\e^y E_1(y)$. The squared norm of $\gamma+\log y$ is $\pi^2/6$ by the first two derivatives of the gamma integral at one. The cross term is $-2$, since
\[
 \int_0^\infty(\gamma+\log y)E_1(y)\dd y
 =\int_0^\infty\e^{-t}(\gamma+\log t-1)\dd t=-1.
\]
Finally, writing $E_1(y)=\int_1^\infty\e^{-ty}\dd t/t$, the remaining square integrates to
\[
 \int_1^\infty\int_1^\infty\frac{\dd t\dd s}{st(s+t-1)}
 =\int_1^\infty\frac{\log s}{s(s-1)}\dd s
 =\frac{\pi^2}{6}.
\]
Thus $\norm{A_*}^2/2=\pi^2/6-1$, completing \tref{risk}.\hfill$\square$
\clearpage
\section{Which laws almost attain the bound?}
Consider any sequence of laws $P_n$ on one of the two time scales, with $h_n\to\infty$. Use $T_n\sim P_n$, $m_n=m(h_n)$ and $L_n=\log m_n$. Runtimes may take the value infinity. Weak convergence below is on the compactified half-line.

\begin{cor}[Near equality for the corrected policy]\label{rigid}
The relation
\[
                  C_{\pi_1}(P_n)=m_n+o(m_n/L_n^2)
\]
holds if and only if
\[
      T_n/m_n\ \Longrightarrow\ \Exp(1)
      \quad\text{and}\quad
      \{\log(1+m_n/T_n):n\ge1\}\ \text{is uniformly integrable}.
\]
\end{cor}
\begin{proof}
The remainder in \eqref{correct} is uniformly $o(L_n^{-2})$ because $N=O(\log L_n)$. Thus near equality means $\norm{M_{P_n}-A_*}\to0$. The common Lipschitz bound in $\log y$ then implies pointwise convergence for every $y>0$, since any fixed discrepancy persists on an interval of positive weight.

Let $\nu$ be a subsequential weak limit of $T_n/m_n$. The difference between the tests at $y$ and at 1 is $\log((v+y)/(v+1))$, bounded and continuous even at 0 and infinity. Hence
\[
          \int\log\frac{v+y}{v+1}\,\nu(\dd v)=A_*(y)-A_*(1).
\]
Differentiating at $y=1$ to all positive orders identifies every positive moment of $1/(1+v)$ with the corresponding moment for the exponential law. All derivatives are bounded for $y$ near one. Polynomial density on $[0,1]$ proves uniqueness of the limit. The nonnegative log statistics therefore converge in distribution, and their expectations converge by the test at 1. Truncation yields uniform integrability.

Conversely, the two stated conditions imply pointwise convergence of $M_{P_n}$, since the difference of the tests is bounded by $|\log y|$. The bound $M_{P_n}(y)\le\sup_n M_{P_n}(1)+|\log y|$ yields convergence in the required norm.
\end{proof}

\paragraph{Why the logarithmic condition matters.}
Write $m=m_n$, $L=\log m$, and take the scaled runtime $T/m$ to be $\max(Y,1/L)$ except for a small mixture weight at $1/(L\log L)$. In integer time round both runtimes up before dividing by $m$. Choose the weight to make $\E(m/T)=mp$. The first component has inverse mean statistic $\E(m/T)=O(\log L)$, the second $(1+o(1))L\log L$, and $mp\sim L$. The weight exists for large $L$ and is asymptotic to $1/\log L$. Weak convergence to $Y$ persists, but the added mass contributes $1+o(1)$ to each fixed log test. Dominated convergence on the first component and the logarithmic Lipschitz bound give $M_P\to A_*+1$ in norm. The work is $m-m/(2L^2)+o(m/L^2)$.
\clearpage
\section{Numerical checks}\label{numeric}
\subsection*{Two inputs at the same moment}
For each $h$ we use real time, first $T=h$ surely, then $T=1$ with probability $1/h$ and infinity otherwise. The columns show $m/h$ and the expected work divided by $h$ for the two policies. The benchmark $m$ is the calibrated worst-case value.
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{rrrrrr}
\hline
 & &\multicolumn{2}{c}{Fixed runtime}&\multicolumn{2}{c}{Rare success}\\
$h$ & $m/h$ & $\pi_0$ & $\pi_1$ & $\pi_0$ & $\pi_1$\\ \hline
2 &2.009700&1.921553&1.927604&2.144128&2.129655\\
10 &4.178090&4.023558&4.047924&4.278314&4.235975\\
100 &6.971165&6.783725&6.827958&7.036337&6.978859\\
1,000 &9.591524&9.396284&9.450756&9.645197&9.588401\\
10,000 &12.128708&11.935828&11.995046&12.174038&12.121194\\ \hline
\end{tabular}
\end{center}
\begin{center}
\includegraphics[width=.985\linewidth]{risk.pdf}
\end{center}
{\small\noindent\textbf{Figure 1.} Vertical axes show $(C_{\pi_j}-m)/h$ in real time. Zero marks the calibrated value. The correction can raise the cost on the fixed-runtime input while reducing the excess on rare successes. Curves join quadrature estimates at 124 values of $h$.\par}

\medskip
At $h=100$ the correction reduces the rare-success cost from about $703.63$ to $697.89$, still above the calibrated $697.12$. It raises the fixed-runtime cost from $678.37$ to $682.80$. Even when both displayed inputs have negative excess, the equalizer still has zero excess and the supremum could be positive. Theorem~\ref{risk} does not assert finite-$h$ dominance.

The quadrature uses \eqref{exactC}. For the correction to the real-time cost, if $u=t/x$, a convenient tail integral is
\[
 \int_t^\infty\partial_x\eta(x,r)\dd r=
 \frac{(1-\alpha)b(u)-(1-\alpha(1+u))H(u)}{w(x)^2}.
\]
This follows from \eqref{local} and $\int_u^\infty H(v)\dd v=\int_u^\infty D(v)\dd v-uH(u)$. The expression handles $t=\infty$ by its limit.
\clearpage
\subsection*{Accuracy and finite checks}
We solve \eqref{hm} by bisection. For real-time work we integrate in $v=\log(1+x)$ on $[0,20]$. Split each convolution at $s=x/2$ and use coordinates $\log(1+s)$ and $\log(1+(x-s)/t)$ on the two halves. Composite ten-point Gauss--Legendre rules with 16 and 32 panels differed by less than $10^{-12}$ in normalized work throughout the figure grid. Eight panels gave discrepancies up to $1.7\cdot10^{-8}$ against 16 panels. Refinement measures sensitivity, with no rigorous bound on discretization or rounding error.

Truncation alone is much smaller. For $h\le10^4$ and $v\ge20$, $pI(x)\ge(\e^v-1)/(10^4(1+v))\ge100v$. Also $\Phi\le v$, $\eta\le 1$ by \eqref{etadef} and $D(u)\le2/(1+u)^2$, and $U_j\le3(1+v)/2$. Thus the omitted work is bounded by $\int_{20}^\infty 2(1+v)\e^{-97v}\dd v<10^{-800}$.

Separate computations with 55 decimal digits checked the derivatives and signs in \eqref{qrule} at 24 pairs of parameters including both choices of $c$. The largest absolute kernel or derivative residual was below $5\cdot10^{-36}$. The projection identity \eqref{proj} was tested at $v=1/9,1,13$, integrating up to $y=150$. The calibrated cutoff identity \eqref{equal} was checked at 72 finite times across the two clocks. These tests are independent of the uniform error argument.

\subsection*{A pairwise-independent example}
In integer time let $m=3$, $p=\log(3)/2$ and $k=2$. Consider the law $P$ on $\{1,2\}$ with mass $2p-1$ at 1, and the mixture $Q=(P_0+Z_3)/2$. Both have reciprocal moment $p$. In \eqref{density} use the centered indicator of cutoff 1 for $g$. Choose $f$ by specifying its signed masses $f(i)H(\{i\})$ at $1,2,3$, zero elsewhere. Set $\eps=1/(2\norm{L_f}_\infty\norm{f}_\infty)$.
\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{ccrr}
\hline
Prefix length&Signed masses&Cost change at $P$&Cost change at $Q$\\\hline
3 & $(1,-2,1)$ & $-6.86392\cdot10^{-4}$ & $0$\\
4 & $(1,-1,0)$ & $-7.59307\cdot10^{-4}$ & $-5.09105\cdot10^{-7}$\\\hline
\end{tabular}
\end{center}
For these tests we grouped all cutoffs at least six into a single cell, using conditional mean survival there. All factors other than survival are constant on that cell in the perturbation integral or multiplied by zero. Direct summation verified every pair marginal and matched \eqref{gain} within $10^{-48}$. The zero in the table follows exactly from \tref{dependence}. Individual tests need not separate every law, which is why the proof mixes a countable family.
\clearpage
\section*{Scope and reproducibility}
The cost model charges only time spent running attempts. It allows exact sampling and real arithmetic in specifying the policy. Numerical inversion of the clock and tail in \sref{clock} would require a separate precision analysis for an implementation with charged overhead. The near-equality criterion concerns $\pi_1$. It does not classify the near-worst laws of all possible schedules.

The ancillary files \texttt{moment.py}, \texttt{poisson.py} and \texttt{figure.py} check the calibrated results, evaluate the corrected clock and reproduce the figure. Reference outputs and environment details accompany them. The calculations illustrate selected laws and cannot certify an asymptotic expansion.

\paragraph{Research disclosure.}
OpenAI Codex searched for related work, developed the mathematical arguments, wrote the manuscript, prepared the figure and ran the numerical checks. This manuscript revises an earlier working draft on the same moment problem. No independent human peer review, formal verification or exhaustive priority assessment is claimed.

\begingroup\small\raggedright

\endgroup
\end{document}